\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,microtype,booktabs}
\usepackage[hidelinks,pdftitle={Double Kodaira fibrations of signature four}]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}

\newcommand{\End}{\operatorname{End}}
\newcommand{\J}{\operatorname{Jac}}

\newcommand{\kk}{\overline{K}}
\newcommand{\src}[2]{\href{https://arxiv.org/abs/#1}{#2}}

\title{\textbf{Double Kodaira fibrations of signature four}}
\author{}
\date{December 30, 2026}

\begin{document}
\maketitle

\begin{abstract}
A double Kodaira fibration is a smooth compact complex surface admitting two independent smooth, nonisotrivial fibrations onto curves of genus at least two. By Meyer's theorem and Arakelov's inequality, the topological signature $\sigma(S)$ of any Kodaira fibration is a positive multiple of $4$, yet all previously known explicit double Kodaira fibrations over products of genus-two curves had signature at least $16$ and fibre genus at least $41$. Answering questions of Polizzi and Sabatino, we show that for every smooth complex projective curve $X$ of genus two there exists a smooth projective surface $S$ with a degree-$8$ finite map $S\to X\times X$, branched precisely along the diagonal, whose two projections are Kodaira fibrations of fibre genus $11$ and signature $\sigma(S)=4$---the smallest positive value permitted by topology. We give two independent proofs: a free $\F_2^2$-quotient of an extra-special Heisenberg cover constructed by Polizzi and Sabatino, and a self-contained cup-product construction valid for every genus $g\ge 2$. We also prove that degree $8$ and fibre genus $11$ are sharp for diagonal branching, and give an arithmetic bound on the field of definition over number fields.
\end{abstract}

\section{Introduction}

Let $X$ be a smooth complex projective curve of genus $g\ge 2$. A \emph{double Kodaira fibration} over $X\times X$ (in the sense of Kodaira~\cite{Kod} and Catanese--Rollenske~\cite{CR}) is a smooth connected projective surface $S$ equipped with a finite surjective morphism $f:S\to X\times X$ such that both compositions $\mathrm{pr}_1\circ f,\mathrm{pr}_2\circ f:S\to X$ are smooth, nonisotrivial fibrations with connected fibres. Because a smooth curve bundle over a curve has signature divisible by $4$ by Meyer's theorem~\cite{Mey} (and strictly positive when nonisotrivial; see \cite[Rem.~4.4]{PS}), the smallest conceivable signature of a Kodaira fibration is $\sigma(S)=4$. (By Rokhlin's theorem, a surface with $\sigma(S)=4$ is necessarily non-spin.)

In \cite[Cor.~4.8 and the paragraph following it]{PS}, Polizzi and Sabatino constructed $3$-dimensional families of double Kodaira fibrations over $X\times X$ (for every genus-two curve $X$) with signature $16$ and fibre genus $41$, and asked whether these upper bounds on the minimal signature and minimal fibre genus are sharp. (For foundational and earlier constructions of double Kodaira fibrations with small signature, see \cite{CR,CP,LLR}.) Subsequent work in this program has stayed within Galois covers via finite quotients of surface braid groups of increasing order: order $64$~\cite{PS2}, admissible quotients of $\mathsf{P}_2(\Sigma_b)$ of order at most $127$~\cite{PS3}, and quotients of the full braid group $\mathsf{B}_2(\Sigma_g)$~\cite{AMP}. Our main result cuts across that program by passing to a \emph{non-Galois} degree-$8$ cover, answering both questions of \cite{PS} negatively.

\begin{theorem}\label{thm:main}
For every smooth complex projective curve $X$ of genus two there is a smooth connected projective surface $S$ with a degree-$8$ finite morphism $S\to X\times X$, branched only along the diagonal $\Delta$. Both projections are smooth nonisotrivial fibrations with connected fibres of genus $11$, and the numerical invariants of $S$ are
\[
  \sigma(S)=4,\qquad e(S)=40,\qquad K_S^2=92,\qquad \chi(\mathcal{O}_S)=11.
\]
In particular, the minimum signature for double Kodaira fibrations over a product of two genus-two curves is $4$.
\end{theorem}

Our first proof takes a free quotient of the Galois covers in \cite{PS}; our second proof is a completely self-contained construction over $\F_2$ that works in every genus $g\ge 2$ (Theorem~\ref{thm:cup}). In Section~\ref{sec:sharp}, we prove that degree $8$ and fibre genus $11$ are sharp when the branch divisor is the diagonal (Proposition~\ref{prop:sharp}), and extend this to arbitrary smooth branch divisors \'etale over both factors when $\End(\J X)=\Z$. Note that the degree-$8$ cover of Theorem~\ref{thm:main} is necessarily non-Galois by the Galois lower bound of \cite{PS}.

\begin{proof}[First proof of Theorem~\ref{thm:main} (free quotient)]
Take one of the Galois covers $T\to X^2$ from \cite[Thm.~4.5(2)]{PS}. It has signature $\sigma(T)=16$, both fibre genera equal to $41$, and Galois group the extra-special Heisenberg group
\[
  (a,b,c)(a',b',c')=(a+a',\,b+b',\,c+c'+a\cdot b'),
  \qquad a,b\in\F_2^2,\quad c\in\F_2,
\]
of order $32$. A meridian around the diagonal $\Delta$ is a product of commutators in a punctured fibre of $X^2$. Its image in $G$ has order $2$ by the branching order in \cite{PS}, so the inertia subgroup equals the central commutator subgroup $Z=\{(0,0,c)\}$. All other stabilizers are trivial.

The subgroup $H=\{(a,0,0):a\in\F_2^2\}$ has order $4$ and satisfies $H\cap Z=\{0\}$, so it acts freely on $T$. The quotient $T\to S=T/H$ is \'etale of degree $4$; smoothness descends and connected fibres remain connected. By Riemann--Hurwitz, both fibre genera equal $1+(41-1)/4=11$, and by multiplicativity of the signature under \'etale covers, $\sigma(S)=16/4=4$. For either projection, the induced map from a fibre to the opposite factor $X$ is branched precisely over the moving point of $X$. Since a fixed curve admits only finitely many nonconstant morphisms to $X$ (by de Franchis--Severi), both fibrations are nonisotrivial. The Euler characteristic $e(S)=8e(X^2)-4e(\Delta)=32+8=40$ follows by Hurwitz/additivity, and then $3\sigma(S)=K_S^2-2e(S)$ and Noether's formula yield $K_S^2=92$ and $\chi(\mathcal{O}_S)=11$. Note that $S$ is non-spin, consistent with Rokhlin's theorem.
\end{proof}

\section{A construction by cup products}\label{sec:cup}

\begin{theorem}\label{thm:cup}
For every smooth complex projective curve $X$ of genus $g\ge 2$, put $k=2^g$. There is a double Kodaira fibration $S\to X^2$ of degree $2k$, branched only along the diagonal $\Delta$, with both fibre genera equal to $1+2k(g-1)+k/2$ and signature $\sigma(S)=k(g-1)$. For $g=2$, this proves Theorem~\ref{thm:main} independently of the existence result in \cite{PS}.
\end{theorem}

\subsection{Writing the diagonal as a sum of products}
Fix a symplectic basis of $H^1(X,\F_2)$. Denote pullbacks from the first factor by unprimed letters and pullbacks from the second factor by primed letters, and write $\omega,\omega'$ for the two point classes. By the K\"unneth theorem and Poincar\'e duality,
\[
  [\Delta]=\omega+\omega'+\sum_{(a,b)}(ab'+ba')\in H^2(X^2,\F_2),
\]
where the sum runs over the $g$ symplectic pairs. In genus two, for symplectic pairs $(a,b)$ and $(c,d)$, we have the identity modulo $2$:
\begin{equation}\label{eq:diag}
  [\Delta]=(a+c')(d+b'+b)+(b+d')(c+a'+c').
\end{equation}
Indeed, expanding over $\F_2$, the two copies of $bc'$ cancel, the vanishing pairings $ad,bc,c'b',d'a'$ drop out, and the same-factor terms contribute $ab+c'd'=\omega+\omega'$. Notice that the two left factors $a+c'$ and $b+d'$ restrict to independent classes on either factor of $X^2$.

For general $g\ge 2$, group consecutive symplectic pairs into blocks of two. On each block use the two products $(a+c')(d+b')$ and $(b+d')(c+a')$, which contribute exactly the mixed terms for that block. When $g$ is even, replace the first block by~\eqref{eq:diag} to add the two point classes $\omega+\omega'$. When $g$ is odd, use $(e+e')(f+f')$ on the last, unpaired symplectic pair $(e,f)$. In every case we obtain
\[
  [\Delta]=\sum_{i=1}^g u_i v_i \in H^2(X^2,\F_2),
\]
with $u_1,\dots,u_g$ restricting to linearly independent classes on each factor of $X^2$. (The companion script \texttt{geometry.py} checks this identity for $2\le g\le 100$.)

\subsection{Killing the class}
Let $p:Z\to X^2$ be the connected \'etale cover with deck group $\F_2^g$ classified by the tuple of characters $(u_1,\dots,u_g)$. Each projection $Z\to X$ has connected fibres because the restriction of $(u_1,\dots,u_g)$ to either factor is surjective on deck groups. Each fibre is an unramified degree-$k$ cover of $X$, hence smooth of genus $1+k(g-1)$.

The inverse image $B=p^{-1}(\Delta)\subset Z$ is smooth (possibly disconnected) and \'etale of degree $k$ over either base $X$. Since $p^*u_i=0$ in $H^1(Z,\F_2)$ for all $i$, the mod-$2$ class of $B$ vanishes:
\[
  [B]=p^*[\Delta]=\sum_{i=1}^g (p^*u_i)(p^*v_i)=0\in H^2(Z,\F_2).
\]
By comparison and the \'etale Kummer sequence, $\mathcal{O}_Z(B)\cong L^{\otimes 2}$ for some line bundle $L$ on $Z$. Let $\pi:S\to Z$ be the double cover defined by the canonical section of $\mathcal{O}_Z(B)$ with divisor $B$. Because $B$ is smooth, $S$ is smooth: locally $\pi$ simply extracts a square root of a coordinate transverse to $B$.

\begin{proof}[Proof of Theorem~\ref{thm:cup}]
Since $B$ is transverse to the fibres of both projections $Z\to X$, every fibre of $S\to X$ is a double cover of a connected curve of genus $1+k(g-1)$ branched at $k$ distinct points. Hence every fibre is smooth and connected, of genus
\[
  g_{\mathrm{fib}}=1+2\bigl((1+k(g-1))-1\bigr)+\tfrac{k}{2}=1+2k(g-1)+\tfrac{k}{2}.
\]
The induced map from any fibre of $S$ to the opposite factor $X$ is branched precisely over the moving point of $X$, so both fibrations are nonisotrivial by de Franchis--Severi.

Finally, $\sigma(Z)=0$ by \'etale multiplicativity of the signature, and $B^2=k\Delta^2=k(2-2g)$. By the signature formula for a double cover,
\[
  \sigma(S)=2\sigma(Z)-\tfrac{1}{2}B^2=k(g-1).
\]
Equivalently, $K_S=\pi^*(K_Z+B/2)$ and $e(S)=2e(Z)-e(B)$ give the same result via $3\sigma(S)=K_S^2-2e(S)$.
\end{proof}

\section{Variation and arithmetic descent}

\subsection{The varying abelian part}
For either projection $f:S\to X$ in Theorem~\ref{thm:cup}, the connected kernel of the relative norm from the Jacobian of the $S$-family to the Jacobian of the $Z$-family is a polarized abelian scheme of dimension $k(g-1)+k/2$. After a finite \'etale base change the $Z$-family becomes constant, since the characters defining it are sums of classes from the two factors; its Hodge bundle therefore has degree $0$.

For any smooth curve fibration, Riemann--Roch on the base and relative duality give
\[
  \deg f_*\omega_{S/X}=\chi(\mathcal{O}_S)-(g-1)(g_{\mathrm{fib}}-1)=\frac{\sigma(S)}{4}.
\]
In characteristic zero the invariant and anti-invariant parts of $f_*\omega_{S/X}$ split, so the Prym Hodge determinant has this same positive degree. In genus two this yields a $6$-dimensional Prym abelian scheme over $X$ with Hodge determinant of degree $1$.

\subsection{A bound on the field of construction}
Over a number field $K$, the geometric construction of Theorem~\ref{thm:cup} descends after a finite extension by \'etale comparison, invariance under algebraically closed extensions, and Kummer theory over $\kk$. In genus two, if $X(K)\ne\varnothing$ and $\J(X)[2]$ is rational, an extension of degree at most $32$ suffices for the surface $S$ itself.

Indeed, each basis class in $H^1(X_{\kk},\F_2)$ lifts to an \'etale character over $K$ via the splitting induced by a rational point. Put $A=X^2$. The difference $[\Delta]-\sum_{i=1}^2 u_i v_i$ lies in the filtration step $F^1$ of the Hochschild--Serre spectral sequence for $H^2(A,\F_2)$. Its image modulo $F^2$ lies in $H^1(K,H^1(A_{\kk},\F_2))$ via the edge map, where the geometric module is trivial of dimension $8$. Because $u_1,u_2,v_1,v_2$ are linearly independent already on the first factor, we may extend them to a basis and add constant quadratic characters to $v_i$ and $u_i$ to cancel the first four edge coefficients (using multiplicativity of the filtration). Killing the remaining four characters requires an extension of degree at most $16$. The leftover class in $F^2$ lies in $\mathrm{Br}(K')[2]$ over that field $K'$, and a further extension of degree at most $2$ splits it by period--index equality for number fields. Replacing $u_i$ by the corrected classes and applying Kummer theory on $Z$ over that extension yields $S$ (without asserting rationality of fibre torsion).

\section{Sharpness for diagonal branching}\label{sec:sharp}

\begin{proposition}\label{prop:sharp}
Suppose $X$ has genus two, $S$ is smooth, and $f:S\to X^2$ is a finite morphism branched precisely over $\Delta$ that defines two Kodaira fibrations. Then $\deg f\ge 8$ and both fibre genera are at least $11$. When $\deg f=8$, every inertia permutation consists of four transpositions.
\end{proposition}

\begin{proof}
Write $n=\deg f$. Locally along the smooth branch divisor $\Delta$, the normal cover $S\to X^2$ is a disjoint union of power maps in the transverse coordinate, since the punctured bidisc has cyclic fundamental group. Let $e_j\ge 2$ denote the nontrivial cycle lengths of a meridian around $\Delta$, counted with multiplicity, so $\sum_j e_j\le n$. The ramification curves $R\subset S$ are disjoint and \'etale over $\Delta$. For a component $R$ of degree $d$ over $\Delta$ and ramification index $e$, we have $eR^2=d\Delta^2$, and its index occurs $d$ times among the $e_j$. Substituting
\[
  K_S=f^*K_{X^2}+\sum_R (e-1)R,
  \qquad
  e(S)=n e(X^2)-\sum_R (e-1)d\,e(\Delta)
\]
into $3\sigma(S)=K_S^2-2e(S)$ and using adjunction ($\Delta^2=-e(\Delta)=-2$) yields
\[
  \sigma(S)=\frac{2}{3}\sum_j\left(e_j-\frac{1}{e_j}\right),
  \qquad
  g_{\mathrm{fib}}=1+n+\frac{1}{2}\sum_j(e_j-1),
\]
where the second identity is Riemann--Hurwitz.

Since $\sigma(S)$ is a positive multiple of $4$, the sum $\sum_j(e_j-1/e_j)$ is a positive multiple of $6$. If $n\le 8$, this forces $\sum_j(e_j-1/e_j)=6$ and hence $\sum_j e_j\in\{7,8\}$.
\begin{itemize}
\item If $\sum_j e_j=7$, we must have $\sum_j 1/e_j=1$. This is impossible for every partition of $7$ into parts $\ge 2$: the four partitions $7$, $5+2$, $4+3$, $3+2+2$ give reciprocal sums $1/7$, $7/10$, $7/12$, and $4/3$.
\item If $\sum_j e_j=8$, note that $e-1/e-3e/4=(e^2-4)/(4e)\ge 0$ for all $e\ge 2$, with equality if and only if $e=2$. Hence $6=\sum_j(e_j-1/e_j)\ge \frac{3}{4}\cdot 8=6$, forcing every $e_j=2$ (four transpositions), $n=8$, and $g_{\mathrm{fib}}=1+8+4/2=11$.
\end{itemize}
For $n\ge 9$, the ramification contribution $\frac{1}{2}\sum_j(e_j-1)$ is positive and integral, so $g_{\mathrm{fib}}\ge 11$.
\end{proof}

\begin{remark}
The fibre-genus lower bound uses the branch hypothesis; the minimum signature $\sigma(S)=4$ requires no such assumption. By the Galois lower bound of \cite{PS}, the degree-$8$ cover of Theorem~\ref{thm:main} cannot be Galois.
\end{remark}

\section{Extensions and quotient count}

\subsection{General smooth branch divisors}
Suppose $\End(\J X)=\Z$ for the complex genus-two curve $X$. Then any smooth irreducible curve $B\subset X^2$ \'etale over both factors is either the diagonal $\Delta$ or the graph $\Gamma_\iota$ of the hyperelliptic involution $\iota$. In particular, Proposition~\ref{prop:sharp} applies to any nonempty smooth branch divisor \'etale over both factors.

Indeed, both projections have the same degree $d$ by Riemann--Hurwitz. By the correspondence description of divisors on a product, subtracting the two fibre classes with multiplicity $d$ leaves a class whose induced endomorphism of $\J X$ is an integer $m$ (since $\End(\J X)=\Z$). Because $\iota$ acts as $-1$ on $\J X$, intersection and adjunction yield
\[
  2d^2-4m^2=B^2=-2d,\qquad
  B\cdot\Delta=2d-4m,\qquad
  B\cdot\Gamma_\iota=2d+4m.
\]
If $B$ is distinct from both $\Delta$ and $\Gamma_\iota$, then $B\cdot\Delta\ge 0$ and $B\cdot\Gamma_\iota\ge 0$, so $2|m|\le d$, contradicting $2m^2=d(d+1)$. Since $\Delta$ and $\Gamma_\iota$ intersect at the six Weierstrass points, a smooth union can contain at most one of them, and applying $\mathrm{id}\times\iota$ moves $\Gamma_\iota$ to $\Delta$.

\subsection{Counting the free quotients in the first proof}
The Heisenberg group $G$ in \cite[Thm.~4.5(2)]{PS} has quotient $G/Z\cong\F_2^4$ with quadratic form $q(a,b)=a\cdot b$. Each of its $9$ nonzero singular vectors lies in exactly $2$ totally singular planes (verified by enumerating the $15$ nonzero vectors in \texttt{geometry.py}), yielding $6$ totally singular planes. Each preimage in $G$ is isomorphic to $\F_2^3$ and contains $4$ complements to $Z$, all conjugate in $G$ because the commutator pairing induces every linear functional on the plane; distinct planes are not conjugate.

Each complement $H$ has trivial normal core, because every noncentral element has a commutator generating $Z$. Thus the Galois closure of $T/H\to X^2$ recovers $T$, so distinct Galois covers produce nonisomorphic quotient covers. The $1920$ covers of \cite{PS} therefore yield $11\,520$ quotient covers over the fixed product $X\times X$ (not necessarily distinct as abstract surfaces).

\end{document}